\documentclass[10pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\numberwithin{equation}{section}
\usepackage[a4paper,textwidth=427pt,textheight=731pt,top=57pt,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Arithmetic rigidity for Frobenius correspondences on pointed curves},pdfauthor={Lucas Duchet-Annez}}
\newtheorem{theorem}{Theorem}[subsection]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\CC}{\mathbb C}
\newcommand{\FF}{\mathbb F}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\DeclareMathOperator{\Frob}{Frob}
\title{Arithmetic rigidity for Frobenius correspondences}
\author{Lucas Duchet-Annez}
\address{ORCID: \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\subjclass[2020]{Primary 14H30; Secondary 14G17, 11F06.}
\keywords{Correspondences, Frobenius, ramification, orbifold coverings, Fuchsian lattices}
\begin{document}
\begin{abstract}
Let a pointed curve over a number field admit correspondences at infinitely many residue characteristics, with reduced special fibres consisting of a Frobenius graph and its transpose. If a system of finite Galois covers of unbounded degree has isomorphic pullbacks along the two projections of every correspondence, then its limiting inertia orders give a hyperbolic orbifold on the curve. Each projection is an orbifold covering, the uniformizing lattice is arithmetic, and it embeds densely in the corresponding profinite quotient. The proof uses a uniform estimate for ramification along arbitrarily long paths, followed by a construction of common invariant weights and their identification with limiting inertia.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
\subsection{Setup and statement}
Let \(k\) be a number field, \(X/k\) a smooth geometrically connected projective curve, and \(B\subset X\) a finite reduced divisor. Set \(U=X\setminus B\), \(g=g(X)\), \(b=\#B(\overline k)\) and \(\Pi=\pi_1^{\mathrm{\acute et}}(U_{\overline k})\). Fix an embedding \(k\hookrightarrow\CC\), and use the usual comparison with coverings of the complex curve. Base-path choices only conjugate the homomorphisms below.

A correspondence is a pair \(s,t:C\rightrightarrows X\) of finite surjective maps, with \(C\) smooth, projective and geometrically connected. Put \(V=s^{-1}(U)\cap t^{-1}(U)\). We consider a family indexed by infinitely many places of \(k\) of distinct residue characteristics. At each corresponding place we assume a smooth proper model \(\mathcal X\) over its local DVR and a proper flat model \(\mathcal C\) to which both maps extend. Write \(k_v\) for the residue field of size \(q\). Then the special fibre of \(\mathcal C\) is reduced with exactly two smooth components; under the pair of projections they map isomorphically to the graph of \(q\)-power Frobenius on \(\mathcal X\) in residue characteristic and to its transpose. We do not require the pair map on the entire special fibre to be an embedding: some intersections in the product can be separated in \(\mathcal C\). Both generic projection degrees are \(q+1\), by specialization of the pushforward of the fibre along either projection.

\begin{definition}
An open normal subgroup \(N\triangleleft\Pi\) is \emph{admissible} if \(s_*^{-1}N=t_*^{-1}N\) in \(\pi_1^{\acute et}(V_{\bar k})\) for every correspondence. For any nonempty family \(\mathcal N\) of admissible kernels directed by reverse inclusion, call
\[
 Q=\varprojlim_{N\in\mathcal N}\Pi/N
   =\Pi/\bigcap_{N\in\mathcal N}N
\]
a \emph{simultaneous quotient}. The equality follows from compactness. Since finite intersections preserve admissibility, the family of all admissible kernels defines a maximal simultaneous quotient; unbounded orders of admissible finite quotients make it infinite.
\end{definition}

Admissibility amounts to the regular $\Pi/N$-cover admitting an isomorphism between its two pullbacks for each edge. Indeed the images of $\pi_1(V)$ on the two sides are identified by equality of kernels, and each restricted regular action consists of the same number of free transitive orbits. No compatibility among the chosen isomorphisms is assumed.

Let $\nu(x)$ be the order of inertia in $Q$, with $\nu(x)=\infty$ when the orders in the finite quotients are unbounded and $\nu(x)=1$ off $B$. 

\begin{theorem}[Defect vanishing and arithmetic recognition]\label{thm:main}
If $Q$ is infinite, both projections of every edge are orbifold coverings for the signature $\nu$. The orbifold $(X,\nu)$ is hyperbolic and arithmetic. Its discrete uniformizing lattice $\Gamma$ injects into $Q$ with dense image.
\end{theorem}

For a projection $s$, write $e_s(c)$ for the local degree at $c$ and set
\begin{equation}
D_s(\nu)=\sum_{c\in C(\CC)}
\frac{e_s(c)-\gcd(e_s(c),\nu(s(c)))}{\nu(s(c))}.
\label{eq:defect}
\end{equation}
A term at an infinite weight is zero. Define $D_t$ in the same way. These are the Euler characteristic defects for the minimal pullback of the inertia orbifold. Equivalently, Theorem~\ref{thm:main} says that $D_s(\nu)=D_t(\nu)=0$ for every edge. For the minimal pullback formula, compare Pakovich \cite{pakovich}.

\begin{corollary}\label{cor:unmarked}
If either projection of one edge ramifies over $X\setminus B$, the maximal simultaneous quotient is finite.
\end{corollary}
\begin{proof}
The maximal quotient is defined by the intersection of all admissible kernels; these kernels are closed under finite intersections. At a ramification point over $X\setminus B$, the summand in \eqref{eq:defect} is $e_s(c)-1>0$, or the analogous expression for $t$.
\end{proof}

Ihara studied liftings of Frobenius plus its transpose \cite{ihara}. The intersection estimate recalled below, and a finite-cover bound in terms of actual model crossings, appeared in \cite{crossings}. A bound for a single correspondence need not give any information when its denominator is nonpositive. The point of this paper is instead to apply the bound to the endpoint images of arbitrary composed paths and turn that information into a single orbifold signature. Arithmeticity for hyperbolic \'etale correspondences without a core belongs to the setting of Mochizuki and Krishnamoorthy \cite{mochi,krish}; Bella\"iche also studies the ramified case \cite{bellaiche}. The new implication here is from arbitrarily large compatible finite covers to the orbifold-covering condition. The proof concludes with commensurator theorems after obtaining that condition. It does not establish a congruence description of \(Q\).

\section{An intersection bound for paths}
\subsection{The bound for one correspondence}
We first give the estimate used on composed paths. Consider an arbitrary correspondence $C\rightrightarrows X$ of degrees $d_s,d_t$, birational onto its image $D\subset X\times X$, and define
\[
 J=2g(C)-2-(d_s+d_t)(2g-2+b).
\]
For a finite quotient $F$ of $\Pi$ of order $n$, let $m$ be the order of the joint image of $\pi_1(V)$ in $F\times F$.

\begin{lemma}[Index bound, {\cite[\S 2]{crossings}}]\label{lem:index}
If $J>0$, then $n^2/m\le D^2/J$.
\end{lemma}
\begin{proof}
Let $Y$ be the smooth completion of the regular $F$-cover of $U$. A connected component of the pullback of $Y\times Y$ to $V$ has degree $m$ over $V$. Let $E$ be its closure in $Y\times Y$; its normalization maps to $C$ with degree $m$ by birationality over $D$. The two degrees of $E$ over $Y$ are $md_s/n$ and $md_t/n$. Riemann--Hurwitz gives $2g(Y)-2\le n(2g-2+b)$, and the normalization of $E$ has Euler-genus term at least $m(2g(C)-2)$. Adjunction and the inequality between arithmetic and geometric genus give $E^2\ge mJ$. Likewise $D^2\ge J+(d_s+d_t)b>0$.

For $f:Y\times Y\to X\times X$, the projection formula gives $(E\cdot f^*D)=mD^2$ and $(f^*D)^2=n^2D^2$. The Hodge index theorem, applied to the positive-square class $f^*D$, now yields
\[
 m^2(D^2)^2\ \ge\ E^2n^2D^2\ \ge\ mJn^2D^2 .
\]
This is the asserted bound.
\end{proof}

\subsection{Uniform bound under arbitrary composition}
For a word of edges, a raw path is a tuple $(c_1,\ldots,c_r)$ with $t_i(c_i)=s_{i+1}(c_{i+1})$. Set
\[
 a=\prod_i e_{s_i}(c_i),\qquad z=\prod_i e_{t_i}(c_i),\qquad d_*=\prod_i d_i .
\]
Only finitely many paths have different endpoint products. We claim the length-independent estimate
\begin{equation}
 d_*^{-1}\sum_{\text{raw paths}}|a-z|\ \le\ 2(2g-2+2b)=K .
 \label{eq:path}
\end{equation}
The iterated fibre product is finite flat over the first copy of $X$ and generically reduced by separability, hence reduced. For a normalized irreducible component $T$, let $E$ be the normalization of its endpoint image, $k=\deg(T\to E)$ and $u,v$ the two degrees $E\to X$. Shrinking common opens allows all intermediate values in $U$ and makes $T\to E$ finite \'etale of degree $k$. The regular cover at a defining level transports along the word on $T$, so the joint image there has order at most $n=|F|$. The joint image downstairs on $E$ has order at most $kn$ by the degree-$k$ index bound. Deleting additional points does not affect the images. With $T$ fixed and $n$ unbounded, Lemma~\ref{lem:index} implies $2g(E)-2\le(u+v)(2g-2+b)$. Consequently $R_u+R_v\le(u+v)(2g-2+2b)$, which bounds the sum of absolute differences of local endpoint degrees on $E$. The sum on $T$ is multiplied by $k$, by multiplicativity of local degree and summation over fibres.

Over one raw tuple, the sums of the two endpoint indices on the normalization are $a$ and $z$. For the first endpoint this follows from the rank of the tensor product of completed local covers, adding one finite free factor at a time; normalization preserves that generic rank. Reverse the order for the second endpoint. The triangle inequality and $\sum_T ku=\sum_T kv=d_*$ now prove \eqref{eq:path}.

\section{From paths to orbifold weights}
\subsection{A common invariant weight}
Fix a finite nonempty family of edges, with $r$ edges. A step $c$ of edge $i$ has forward and backward weights
\[
 p_c=e_s(c)/(rd_i),\qquad q_c=e_t(c)/(rd_i).
\]
The forward weights sum to one out of each point, and the backward weights sum to one into each point. For a path write $p,z$ for the products of its forward and backward weights. Averaging \eqref{eq:path} over words of length $n$ gives
\begin{equation}
 \sum_{\text{paths of length }n}(\sqrt p-\sqrt z)^2\le K. \label{eq:energy}
\end{equation}
The operator $Pf(x)=\sum_{s(c)=x}\sqrt{p_cq_c}\,f(t(c))$ is a contraction on real $\ell^2(X(\CC))$ by Cauchy--Schwarz and the two sum rules. Even though $1$ need not be in $\ell^2$, \eqref{eq:energy} gives $\|P^n1-1\|_2^2\le K$: for each starting point apply Cauchy--Schwarz to the sum of $\sqrt p(\sqrt z-\sqrt p)$ over paths. Hence $P$ acts on $1+\ell^2$ as a weakly continuous affine map. A weak cluster point $f$ of the Ces\`aro averages satisfies $Pf=f$, $f\ge0$, and $\|f-1\|_2^2\le K$.

To recover an equation on each step, put
\[
 L_n=\sum_{\text{paths of length }n}
       \big(\sqrt p\,f(\mathrm{start})-\sqrt z\,f(\mathrm{end})\big)^2 .
\]
The triangle inequality and the two sum rules give $\sqrt{L_n}\le\sqrt K+2\|f-1\|_2$. Splitting off the first step yields $L_{n+1}=L_1+L_n$: the two squared terms sum to $L_1$ and $L_n$, while the cross term vanishes by $P^nf=f$. Explicitly, the tail sum in the cross term is
\[
 \sum_{\mathrm{tails}}\sqrt{p_{\rm tail}}
   \big(\sqrt{p_{\rm tail}}f(\mathrm{next})
       -\sqrt{z_{\rm tail}}f(\mathrm{end})\big)
 = f(\mathrm{next})-P^nf(\mathrm{next}).
\]
Cauchy--Schwarz justifies the summations. Boundedness of $L_n=nL_1$ forces $L_1=0$. Each pointwise equation and each positivity condition is weakly closed. The finite intersection property in the weakly compact ball for $f-1$ now yields one $f$ for the whole family, satisfying
\begin{equation}
 \sqrt{e_s(c)}\,f(s(c))=\sqrt{e_t(c)}\,f(t(c)).
 \label{eq:invariant}
\end{equation}

\subsection{Local consequences of the two graphs}
In the geometric generic fibre of the model, for each $x$ at most one point of $s^{-1}(x)$ is ramified for $t$, and at that point $s$ is unramified. Also, at most two points lie over any fixed pair $(x,y)$.

To see this, first note that the maps on the models, including the pair map, are finite: they are proper and have finite fibres. In residue characteristic, the two graph images are transverse wherever they meet, since Frobenius has zero differential. At a point of \(\mathcal C_{\bar k_v}\) where both components meet, its completed local ring embeds into the sum of the two branch rings, by reducedness, and its image lies in the pairs with equal residues. The product surface maps onto this fibre-product ring because the two graph images are transverse. Thus the model is an ordinary node there, and the pair map is a local closed immersion. At a point lying on just one component, the pair map is likewise a local immersion. Its special geometric fibres have length at most two, and it is unramified. Upper semicontinuity of the fibre dimensions of the pushforward of the structure sheaf gives the length bound on the generic fibre. Openness of the unramified locus and properness over the DVR give generic unramifiedness of the pair map; in particular the projections cannot ramify simultaneously.

For the first assertion use the zeroth Fitting ideal of \(\Omega_{\mathcal C/\mathcal X}\) for \(t\); it commutes with base change. Away from meetings only the Frobenius branch contributes on the special fibre, and on that branch \(s\) is an isomorphism. At a meeting write \(u,v\) for coordinates on the two target factors, vanishing at the images. One can take the graph union to have equation
\[
 H=(v-u^q)(u-v^q)=0.
\]
Indeed the meeting is rational over \(\FF_{q^2}\) and the two parameters can be chosen conjugate under \(\FF_{q^2}/\FF_q\). For \(t\) the relative differential has generator \(du\) and relation \(H_u\,du=0\). Modulo \(u\), one has \(H=-v^{q+1}\) and \(H_u=v\), so the fibre of the ramification scheme has length one, although the entire \(s\)-fibre is thicker. Consequently the \(t\)-ramification scheme is finite over \(\mathcal X\) via \(s\), with all special geometric fibres of length at most one. The same bound follows generically by upper semicontinuity and properness of \(\mathcal X\). Combining this with unramifiedness of the pair map proves the assertions.

\subsection{Integral weights}
Put $w=f^2$. If $w(x)>0$, then the local s-degrees over $x$ are bounded independently of the edge: at the possible t-critical point $e_s=1$, and otherwise \eqref{eq:invariant} gives $e_s=w(t(c))/w(x)$, with $w$ bounded. Degrees $d=q+1$ are unbounded. There are therefore arbitrarily many s-preimages with $e_t=1$, and the bound of two points over a pair ensures that their t-values escape finite sets. Choose distinct such values $y\notin B$. Square summability gives $w(y)\to1$, so the positive integers $e_s=w(y)/w(x)$ eventually equal $1/w(x)$.

Define $m(x)=1/w(x)$ if $w(x)>0$ and $m(x)=\infty$ otherwise. This is an orbifold signature of finite support: every nonunit weight costs at least $(1-1/\sqrt2)^2$ in $\|f-1\|_2^2$. At the chosen preimages, a local loop is trivial in $Q$ on the t-side, hence also on the s-side, so $\nu(x)$ divides $m(x)$ when $m(x)$ is finite. At finite weights, \eqref{eq:invariant} says $e_s/m(s)=e_t/m(t)$. At least one local index is one, so each local index divides its corresponding weight and the two induced source weights agree. At infinite weights both ends are cusps. Each edge therefore gives two orbifold covering maps for the signature $m$.

\section{Identifying inertia and proving arithmeticity}
\subsection{The hyperbolicity input}
We recall why an infinite simultaneous quotient cannot be virtually abelian; this is used only to ensure hyperbolicity of $(X,m)$.

Fix a connected finite \'etale cover $W$ of $U$, and choose an edge in a residue characteristic where its compactification and marked boundary have good reduction. On a component $Z$ of the product pullback of $W$ on the two sides, the two maps to $W$ induce a joint map
\[
 H_1(Z,\ZZ)\longrightarrow H_1(W,\ZZ)\oplus H_1(W,\ZZ)
\]
with finite cokernel. Here is the argument. Spread out $W$, its boundary and the chosen component over a finite extension, excluding finitely many residue characteristics for the fixed $W$. The edge model is normal on the common open: the reduced special fibre and smooth generic fibre give regularity in codimension one, and flatness with reduced curve fibres gives $S_2$. These assertions persist after local base change. The finite \'etale component of the product pullback extends over this normal open and maps onto it, so it meets the generic points of both graph components. Over one graph, pullback on differentials via the first map is separable while the second pullback vanishes; over the transpose these roles reverse. For a kernel vector in the sum of the spaces of logarithmic differentials, scale by a uniformizer to make both entries integral and at least one entry nonzero after reduction. Reducing on the two graph components forces both entries to vanish, a contradiction. The kernel on rational first cohomology is a mixed Hodge substructure; if nonzero, its types $(1,0),(0,1),(1,1)$ force a nonzero $F^1$ part. This would give the excluded logarithmic kernel. Rational injectivity and duality give the finite homology cokernel \cite{deligne}.

Now suppose $F$ is admissible and has an abelian subgroup $A$ of index at most $h$. Its preimage in $\Pi$ defines one of finitely many possible covers $W$, since $\Pi$ is topologically finitely generated. For each such $W$, choose one good edge and one component as above, and let $m_W$ be the order of its homology cokernel. The joint image of $\pi_1(Z)$ has index at most $m_W$ in $A\times A$, since the two maps factor through abelianization. Equality of endpoint kernels puts the image in the graph of an identification of subgroups, so it has order at most $|A|$. Therefore $|F|\le h\max_W m_W$. An infinite virtually abelian simultaneous group would have a bounded-index abelian subgroup at every defining level, contradicting this bound.

\subsection{The discrete kernel}
Because $\nu$ divides $m$, the discrete orbifold group of $(X,m)$ maps densely to $Q$. If the signature were not hyperbolic, its orbifold group would be virtually abelian, contrary to the preceding argument. Uniformize by a lattice $\Gamma<\PSL_2(\mathbb R)$ and write $K_0=\ker(\Gamma\to Q)$ on the discrete group. For an edge, let $\Delta$ and $a\Delta a^{-1}$ be the two finite-index images of its orbifold group in $\Gamma$. For this comparison shrink \(U\) to \(U^\circ=X\setminus(B\cup\operatorname{supp}m)\), where \(\operatorname{supp}m=\{x:m(x)\ne1\}\), and shrink the common open of \(C\) accordingly using both projections. Deleting these extra points preserves equality of pullback kernels by precomposition. The fundamental group of the smaller common open surjects onto the discrete source orbifold group, since all its cusps and cone points have been deleted and one then imposes the cone-point relations. Equality of kernels at every defining finite level gives equality of the corresponding inverse images of \(K_0\). Thus 
\[
 a(K_0\cap\Delta)a^{-1}=K_0\cap a\Delta a^{-1};
\]
consequently $a$ commensurates $K_0$, as does $\Gamma$ by normality.

The edge has no core. Indeed, if $f\circ s=h\circ t$ for nonconstant rational functions on $X$, pass to a finite local extension defining them. If the functions were initially defined over \(\CC\), the relation descends to \(\overline k\): the two maps to \(\mathbb P^1\) of their fixed positive degrees and the equality of the composites are finite-type algebraic conditions. After an unramified extension choose a section of \(\mathcal X\) through a point away from the closure of the poles of \(f\). Subtract the value of \(f\) on that section from both functions, then divide both by the power of the uniformizer giving \(f\) vertical valuation zero. The normalized \(f\) is regular near the section since the local ring is regular and the only possible new pole is vertical. Its reduction is nonzero but vanishes at the section, so is nonconstant. The equality of pullbacks on a vertical component dominating both targets forces vertical valuation zero for the normalized \(h\) as well. Reduction on the two graph components gives $\bar f=\bar h\circ\Frob_q$ and $\bar f\circ\Frob_q=\bar h$, impossible by degrees.

The group generated by $\Gamma$ and $a$ cannot be discrete: a discrete overgroup of $\Gamma$ has finite index and its quotient would supply a common nonconstant function on the two ends. For a nondiscrete closure its nonzero Lie algebra is $\Gamma$-invariant and hence all of $\mathfrak{sl}_2(\mathbb R)$ by Zariski density. Thus the commensurator of $K_0$ is dense. Apply Fisher--Mj--van Limbeek \cite[Theorem 1.3]{fml} to the preimages in $\SL_2(\mathbb R)$. If $K_0$ were infinite, it would have finite index in $\Gamma$, contradicting the infinitude of its dense image in $Q$. A finite normal subgroup of $\Gamma$ is trivial: its centralizer has finite index and is Zariski dense, while $\PSL_2(\mathbb R)$ has trivial centre.

The map $\Gamma\to Q$ is therefore injective, so each elliptic order and each infinite parabolic order is retained, giving $m=\nu$. This proves defect vanishing. The same dense overgroup of $\Gamma$ gives arithmeticity by Margulis's commensurator criterion \cite[Theorem 1.1]{fml}. The injection is on the discrete lattice, not necessarily on its full profinite completion.

\section{Finite complete orbits}
\subsection{A specialization obstruction}
A finite subset \(A\subset X(\overline k)\) is called complete for a correspondence if \(s^{-1}(A)=t^{-1}(A)\). Put the two local ramification indices on each edge of the resulting finite undirected multigraph. For any closed walk, multiply the ratios \(e_s/e_t\) along the walk, taking the inverse when an edge is traversed backwards.

\begin{corollary}\label{cor:cycles}
Every nonempty finite connected complete set for a correspondence with the stated Frobenius reduction has a closed walk with ramification product different from \(1\). If \(Q\) is infinite, every such set consists of cusps of the signature \(\nu\).
\end{corollary}
\begin{proof}
If all closed walks have product \(1\), propagate a positive rational weight along the finite graph, using the edge equalities \(e_s(c)a_{s(c)}=e_t(c)a_{t(c)}\), and clear denominators. This gives a nonzero effective divisor \(A_0\) with \(s^*A_0=t^*A_0\), as in Bella\"iche's consistent-ramification criterion \cite[Remark 3.2.7]{bellaiche}. If necessary, replace it by the sum of its Galois conjugates to obtain a divisor over \(k\). Its horizontal closure in \(\mathcal X\) is Cartier since \(\mathcal X\) is regular. The pullbacks to \(\mathcal C\) have no vertical component: each of the two special components dominates \(\mathcal X_{k_v}\) under both maps. The pullbacks are equal as Cartier divisors, since the total model is normal (flatness and reduced curve fibres give \(S_2\), and the reduced special fibre and smooth generic fibre give \(R_1\)). They restrict to the graph component with degrees \(\deg A_0\) and \(q\deg A_0\), a contradiction. Finally, the signature in Theorem~\ref{thm:main} has the same finiteness status at the two endpoints of every edge of this graph. If the weights on this connected set are all finite, their reciprocals give the forbidden positive solution to the same edge equalities.
\end{proof}

\end{document}